\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}

\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\mk}[1]{\hypersetup{pdfauthor={Mingon Kim},pdftitle={#1}}\title{#1}\author{Mingon Kim\\[2pt]\small Independent researcher, Busan, Republic of Korea}\date{}}
\mk{Real zeros of coefficientwise powers of quintics}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Raising each coefficient of a real-rooted quintic with positive coefficients
to a real power $p\ge 7/5$ gives five distinct negative roots.
For normalized reciprocal quintics the set of exponents preserving
negative real zeros is exactly $\{1\}\cup[\rho,\infty)$, where $\rho>1$
solves $2^\rho+5^{1-\rho}=3$. The exponent $8/7$ separates the two
classes. The general bound follows from four alternating signs, with
the two independent sign tests reduced to inequalities in one variable.
\end{abstract}
\normalsize

\section{Two preservation problems}
For $f(X)=\sum_{j=0}^5a_jX^j$ with $a_j>0$, write
$T_pf(X)=\sum_{j=0}^5a_j^pX^j$. All real zeros of $f$ are negative.
Wang and Zhang \cite{WZ} established eventual preservation of real zeros
in fixed degree. Khare \cite[Question 38.4]{K} asks for the exponents
that work up to a prescribed degree. Recent work treats the quartic
problem \cite{Q} and powers of binomial rows \cite{KM}. We consider
degree exactly five and allow repeated input roots.

\begin{theorem}\label{general}
If $f$ has only real zeros and $p\ge7/5$, then $T_pf$ has five
distinct negative real zeros.
\end{theorem}
\begin{theorem}\label{recip}
Put $R_{a,b}=1+aX+bX^2+bX^3+aX^4+X^5$. The map $T_p$
preserves negative real zeros for every such $R_{a,b}$ having only
negative real zeros if and only if $p=1$ or $p\ge\rho$.
Here $\rho$ is the unique root above one of $2^p+5^{1-p}=3$.
\end{theorem}
\begin{proposition}\label{sep}
The exponent $8/7$ preserves the class of Theorem~\ref{recip}, but
$T_{8/7}((1+X)^4(X+2^{-16}))$ fails to split over $\R$.
\end{proposition}
The optimal bound for arbitrary quintics is left open. The reciprocal
case has a single extremal test input, while the general proof determines
four signs relative to a scale determined by each input.

\newpage
\section{The reciprocal threshold}
Write $P(a)=a^2+2a+5$. The exact coefficient region is
\begin{equation}\label{cone}
  a\ge5,\qquad 3a-5\le b,\qquad 4b\le P(a).
\end{equation}
Indeed, take $u,v$ with $u+v=a-1$ and $uv=b-a-1$.
Then $R_{a,b}=(1+X)(1+uX+X^2)(1+vX+X^2)$.
Each quadratic has negative real roots precisely when its parameter
is real and at least two, as follows by using the product of its roots.
For a given $a\ge5$, the smaller parameter is
$(a-1-\sqrt{P(a)-4b})/2$. Reality and the lower bound two give
exactly \eqref{cone}.

\begin{proof}[Proof of Theorem~\ref{recip}]
Testing $(a,b)=(5,10)$ shows that $p\ge1$ and
\begin{equation}\label{necessary}
  3\cdot5^p-5\le 10^p .
\end{equation}
Assume these two conditions. For $a\ge5$ the function
$(3a-5)^p-3a^p$ is nondecreasing, since its derivative is
$3p((3a-5)^{p-1}-a^{p-1})$. This gives $b^p\ge3a^p-5$.

For the upper boundary, the derivative of $P(a^p)/P(a)^p$ has the
sign of the following expression, with $s=a^p$:
\[
 (2s^2+2s)P(a)-(2a^2+2a)P(s)
 =2(s-a)(as+5a+5s+5)\ge0.
\]
At $a=5$ we need $4\cdot10^p\le P(5^p)$. Divide by $10^p$.
The right side becomes
$(5/2)^p+2(1/2)^p+5(1/10)^p$.
Each term $x^p$ is at least $x+x\log x\,(p-1)$, by the exponential
tangent inequality. The combined tangent has value four at one and
slope $2\log(5/4)>0$. Consequently
\[
 4b^p\le 4^{1-p}P(a)^p\le P(a^p),
\]
as required.

Finally, \eqref{necessary} says $g(p)=2^p+5(1/5)^p-3\ge0$.
Both summands with variable exponent have positive second derivative.
We have $g(1)=0$, $g(2)>0$, and $g(11/10)<0$. For the last sign,
raising to the tenth power verifies
$2^{11/10}<268/125$ and $(1/5)^{11/10}<213/1250$.
Strict convexity and continuity give the unique second root and
the asserted range.
\end{proof}

\section{Four scales for a general input}
Set $s_i=\sqrt{a_{i-1}/a_{i+1}}$ for $1\le i\le4$.
We will show that these scales increase strictly and that
$T_pf(-s_i^p)$ has sign $(-1)^i$. Reversing the coefficients
replaces $s_i$ by $1/s_{5-i}$ and reverses the evaluation sign.
Thus two sign tests suffice.

\newpage
\subsection*{Bounds on the normalized rows}
Let $(A,B,C,D,E,F)$ denote the coefficients of any positive multiple
of $f(sX)$ or its reversal, in increasing order of degree, with $s>0$.
We use these seven nonnegative expressions:
\begin{align}
 &2B^2-5AC,\quad C^2-2BD,\quad D^2-2CE,\quad 2E^2-5DF, \label{newton}\\
 &B^2C-4AC^2+3ABD,\qquad 2BCE-3BD^2+C^2D,\label{rows}\\
 &3B^2C^2-10AC^3+(30ABC-8B^3)D-25A^2D^2.\label{cubic}
\end{align}
Here is a reproducible polynomial certificate for all seven inequalities.
After dividing the row by $A$, its generating polynomial has the form
$\prod_{j=1}^5(1+t_jX)$ with $0<t_1\le\cdots\le t_5$.
Set $t_j=g_1+\cdots+g_j$. For each of \eqref{newton}--\eqref{cubic},
all coefficients after substitution are nonnegative. The complete
calculation can be performed in $\mathbb Z[g_1,\ldots,g_5]$ as follows.
\begin{quote}\small
Start with $(c_0,\ldots,c_5)=(1,0,0,0,0,0)$. For $j=1,\ldots,5$,
replace $c_i$ by $c_i+t_jc_{i-1}$ for $i=j,j-1,\ldots,1$ in that order.
Substitute $(c_0,\ldots,c_5)$ for $(A,\ldots,F)$ in each expression,
collect equal exponent vectors and check that every coefficient is
nonnegative.
\end{quote}
The supplied integer check uses convolution on exponent vectors.
Its evaluation lemma and \texttt{input\_bounds\_of\_order} justify the
test for all real nonnegative gaps. Homogeneity restores the original
row. In particular, \eqref{newton} implies strict log concavity, so
the successive ratios $a_{i-1}/a_i$ increase, as do the $s_i$.

Normalize to $f(s_iX)/(a_i s_i^i)$. The two neighbors of the central
coefficient are equal. Denote their value by $u$ and put $x=u^2$.
Equations \eqref{newton}--\eqref{rows} give
\[
\begin{array}{ccl}
i&\text{normalized row}&\text{bounds}\\ \midrule
1&(u,1,u,v,b,h)& x\le 2/5,\quad v\ge(4x-1)/3,\quad b\le v/6,\\
2&(v,u,1,u,b,h)& x\le 1/2,\quad b\ge(3x-1)/2,\quad h\le b/7.
\end{array}
\]
Indeed, in the first row $v\le x/2$ and $b/v\le v/(2u)\le u/4$.
In the second, $b\le x/2$ and $h/b\le2b/(5u)\le u/5$.
In particular $b\le u$ in row one and $h\le u$ in row two.
For row two set $y=\sqrt{1-2x}$. Multiplying \eqref{cubic} by $x$
gives $(1-3x+5vx)^2\le y^6$. Hence
\[
 v\ge(3x-1-y^3)/(5x)=(1+y)(1-2y)/(5(1-y)).
\]

\newpage
\subsection*{Endpoint signs}
At $p_0=7/5$ the required positive quantities for the normalized rows
are $1-2u^{p_0}+v^{p_0}+h^{p_0}-b^{p_0}$ and
$1-2u^{p_0}+v^{p_0}+b^{p_0}-h^{p_0}$, respectively.
Writing $z_+=\max(z,0)$, the preceding bounds give lower estimates
\begin{align*}
 L_1(x)&=1-2x^{7/10}+(1-6^{-7/5})\pos{\frac{4x-1}{3}}^{7/5},\\
 L_2(y)&=1-2\left(\frac{1-y^2}{2}\right)^{7/10}
  +\pos{\frac{(1+y)(1-2y)}{5(1-y)}}^{7/5}\\
 &\hspace{25mm}+(1-7^{-7/5})\pos{\frac{1-3y^2}{4}}^{7/5}.
\end{align*}
Here $0\le x\le2/5$ for the first estimate and $0\le y<1$ for
the second. For $y\ge3/5$ it suffices that $2(8/25)^{7/10}<1$.

For completeness, the following rational interval test specifies the
finite part of the proof. Begin with $[0,2/5]$ or $[0,3/5]$.
For each interval $[l,r]$ bound the expression from below by
$1-2H+(1-D)B+V$. In the table, round $H,D$ upwards and $B,V$ downwards.
\[
\begin{array}{c|cccc}
 & H&D&B&V\\ \midrule
1&r^{7/10}&(1/6)^{7/5}&\pos{(4l-1)/3}^{7/5}&0\\[2pt]
2&((1-l^2)/2)^{7/10}&(1/7)^{7/5}&\pos{(1-3r^2)/4}^{7/5}&
\pos{\frac{(1+r)(1-2r)}{5(1-r)}}^{7/5}
\end{array}
\]
The last base decreases because $(1+r)(1-2r)/(1-r)=1-2r^2/(1-r)$.
Use the two consecutive multiples of $10^{-12}$ enclosing each power,
taking the exact value for a lower endpoint when possible. A bound $z$
on $w^{7/j}$ is certified by comparing $z^j$ with $w^7$.
Accept an interval if $D\le1$ and the lower bound is positive.
Otherwise split it at its midpoint. In both cases all intervals pass
within twelve bisection levels, as verified by \texttt{SignWindows}.

\subsection*{Persistence in the exponent}
Divide each normalized sign by $u^p$. It has the form
$d^p-2+a^p+b^p-c^p$, with $d=1/u\ge\sqrt2$, $a,b>0$ and $0<c\le1$.
Since $t^p\log t\ge-1/(ep)$ for $t>0$, its derivative is at least
$d^p\log d-2/(ep)>0$ for $p\ge7/5$. Indeed
$2^{7/10}>8/5$, $\log2>2/3$ and $e>27/10$.
Thus both signs persist. Rescaling gives the desired signs at
$-s_1^p,-s_2^p$ and reversal supplies the other two.
Together with the signs at zero and far to the left these yield five
disjoint intervals, each containing a root. This proves Theorem~\ref{general}.

\newpage
\section{A separating exponent}
\begin{proof}[Proof of Proposition~\ref{sep}]
Seventh powers give $5^{8/7}<6293/1000$ and $10^{8/7}>1389/100$.
These bounds imply \eqref{necessary}. To detect failure outside the
reciprocal class, put $\mathcal L_x(g)=g'(x)^2-g(x)g''(x)$.
The product identity
\[
 \mathcal L_x(gh)=h(x)^2\mathcal L_x(g)+g(x)^2\mathcal L_x(h)
\]
shows that $\mathcal L_x(g)\ge0$ for every real $x$ if $g$ splits over
$\R$, by induction over the linear factors.

Let $t=2^{-16}$ and $g=T_{8/7}((1+X)^4(X+t))$. Before taking
powers the row is $(t,1+4t,4+6t,6+4t,4+t,1)$.
For each of the first five entries $w$ the following integer $m$
satisfies $m^7<10^{42}w^8<(m+1)^7$:
\[
\begin{array}{c|rrrrr}
 w&t&1+4t&4+6t&6+4t&4+t\\ \midrule
 m&3&1000069&4876182&7750340&4876075
\end{array}
\]
Inserting these enclosures gives
$g(-1)>1/1000$, $|g'(-1)|<1/100$ and $g''(-1)>1$.
Therefore $\mathcal L_{-1}(g)<0$.
\end{proof}

\section*{Verification and contributions}
\noindent The three main statements are formalized in the following files.
\begin{center}\small
\begin{tabular}{lll}\toprule
Result & Lean module & Declaration \\ \midrule
Theorem~\ref{general} & RealRootedQuintic & \texttt{five\_distinct\_negative\_roots}\\
Theorem~\ref{recip} & QuinticCore & \texttt{exact\_reciprocal\_threshold}\\
Proposition~\ref{sep} & Separation & \texttt{reciprocal\_pass}, \texttt{failure}\\ \bottomrule
\end{tabular}
\end{center}
The proof environment is Lean 4.19.0 with
mathlib v4.19.0. The coefficient and subdivision checks use
\texttt{native\_decide}, so the first theorem relies on Lean's native
evaluation mechanism. Mingon Kim directed the research.
OpenAI Codex developed the proofs, implemented the calculations and
formalizations, and drafted the manuscript.

\end{document}